\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.07in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\prob}{\mathbb P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\He}{\operatorname{He}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\N}{\mathcal N}

\newcommand{\1}{\mathbf 1}
\title{Samples and communication in Gaussian correlation testing}
\author{Joshua Nunley}
\date{}
\begin{document}
\maketitle
\begin{abstract}
One party observes Gaussian vectors and the other observes paired Gaussian scalars. Neither knows the direction of their possible correlation. We determine the joint costs of samples and communication in each direction for testing independence against correlation of length at least \(\tau\), for \(0<\tau\le1/2\) and any common error bound in \((0,1/3]\). A single exchange attains the region up to absolute factors, even against arbitrary interaction. Near the sample limit, forbidding the scalar observer to speak can increase the cost of the vector message beyond its unlimited-sample price. A short message of scalar signs lets the vector observer learn a weak direction for testing on fresh samples. At error \(1/3\), with unrestricted samples, the total communication order \(\sqrt d/\tau^2\) holds up to and including perfect correlation.
\end{abstract}

\section{The three resources}
Let Alice observe the rows of an \(N\times d\) matrix X of independent standard Gaussians, and let Bob observe
\[
                  Y=X\rho+\sqrt{1-\|\rho\|^2}\,Z
\]
with \(Z\) an independent standard Gaussian in \(\R^N\). The unknown vector \(\rho\) belongs to the Euclidean unit ball in \(\R^d\). Bob must decide between \(\rho=0\) and \(\|\rho\|\ge\tau\). The null error and each alternative error must be at most \(e^{-L}\), with \(\ln3\le L<\infty\). The sample size N is finite. Unrestricted sample supply allows arbitrarily large finite N.

We use a binary sign throughout, with \(\sgn(0)=+1\). A measurable binary protocol may use public and private coins whose joint law is independent of the observations and does not depend on \(\rho\). The public coins and transcript determine who speaks next or whether the conversation has ended. Bob's final decision uses his own view. Write b and q for the integer bounds on bits sent by Alice and Bob respectively, on every path and for every choice of coins.

With no return bits, a natural price is one scalar testing problem per coordinate. Yet those tests reuse the same scalar observations, and a single message from Bob can affect all the coordinates at once. Whether that advantage is useful also depends on how many samples remain after the first message.

\begin{theorem}\label{t:bill}
For \(d\ge1\), \(0<\tau\le1/2\), put
\[
 S=\frac{\sqrt{dL}+L}{\tau^2},\qquad
 W=\frac{dL}{\tau^2},\qquad R=\frac{dL}{\tau^4}.
\]
There is an absolute \(a>0\) such that every feasible triple satisfies
\begin{align}
 & N\ge aS,\qquad b\ge1, \label{e:sample}\\
 & b+dq\ge aW, \label{e:scalar}\\
 & \frac bW+\frac{q(b+q)}R\ge a, \label{e:product}\\
 & \frac{b(N+d)}{dR}+\frac{Nq}R\ge a. \label{e:supply}
\end{align}
Conversely for any fixed \(a>0\), triples satisfying these conditions are feasible with at most \(C_aN\) samples, \(C_a b\) bits from Alice and \(C_a q\) bits from Bob. Bob need only send one message followed by one reply from Alice.
\end{theorem}

A zero budget remains zero. The theorem concerns orders of all three resources, and makes no claim about transition constants at an exactly specified sample size. With the same constant-factor latitude on samples, taking \(q=0\) gives
\[
                 b\asymp W+\frac{dR}{N+d}
                 \qquad(N\gtrsim S).
\]
For fixed L and \(N\) of order S, the ratio to the large-sample one-way price W is of order \(\min(\tau^{-2},\sqrt d)\). At the opposite extreme \(O(S)\) scalar signs and a single vector bit suffice. Between these choices, the term \(Nq\) in \eqref{e:supply} limits how far a short exploratory message can reduce the reply.

\begin{theorem}\label{t:edge}
At error \(1/3\) and \(0<\tau\le1\), the minimum total communication with unrestricted sample supply is of order \(\sqrt d/\tau^2\). The lower bound only needs the alternatives of length exactly \(\tau\).
\end{theorem}

Here and below absolute comparison constants may change from line to line. The radius distinction matters. Our confidence lower bound uses power on an interval of radii, whereas the fixed-error proof works even at the singular endpoint.

\subsection{Context and proof strategy}

Sahasranand and Tyagi~\cite{ST} consider the same Gaussian experiment with plentiful samples. Their null hypothesis is the correlated case. For one-way communication their Theorems~2 and 4 give the benchmark W in our small-threshold range. To apply the lower bound directly at equal errors, take \(L\ge\ln4\). Then
\(e^{-L}+e^{-L(1-\tau)/(1+\tau)}\le1\).
For \(\ln3\le L<\ln4\), take a majority of 27 independent copies on fresh rows. The errors are at most \(e^{-27/18}<1/4\) and the bit cost increases by only a constant factor. Our proof of \eqref{e:scalar} is independent of this reduction.

There is a discrepancy with Theorem~5 in the arXiv v1 and author copies specified in~\cite{ST}. At \(\tau=1/4\) and both error bounds \(1/16\), the stated interactive lower bound would require at least
\(d((15/16)\log_2 16-1)/\tau^2=44d\)
bits. Reversing the hypothesis labels does not affect the two equal bounds. Alice can send a constant bit first, Bob the signs of his first \(m=O(\sqrt d)\) observations, and Alice the result of a norm test. Bob can then report the decision. Section~\ref{s:upper} gives a finite example valid for every \(N\ge m\). We restrict this comparison to the two specified texts. We have not checked the final paginated edition.

A pointwise example isolates the problem with a maximum-coordinate charge. At \(\rho=t(1,\ldots,1)/\sqrt d\) for fixed \(0<t<1\), transmit the sign of the sum of the coordinates of the first vector, the sign of the paired scalar, and a constant bit. The probability of sign agreement is \(1/2+\arcsin(t)/\pi\) by the planar Gaussian angle formula, compared with \(1/2\) under independence. The relative entropy of even this binary statistic is bounded below by a positive constant independent of d. The proposed bound on the divergence in the interactive argument would give at most \(3t^2/d\). Product tensorization for independent pairs, as in Lemma~9.3 of the conference version of~\cite{HLPS}, does not apply to the d coordinate pairs sharing a single scalar sequence. The pointwise example diagnoses a proof step. The preceding uniform test addresses the theorem itself.

Hadar, Liu, Polyanskiy and Shayevitz~\cite{HLPS} provide interactive comparison inequalities for Gaussian pairs. We give a direct comparison for each coordinate under the null, retaining the information charges until after summation. For the finite-sample restriction we change the alternative to a nearby mixture with simple conditional covariance. The two marginals of an independent comparison law are moved separately into each transcript rectangle. A cancellation on the full partition prevents charging the entire success of the mixture to either speaker alone.

A different argument is needed for \eqref{e:product}. We refine transcript rectangles using Gaussian protocol methods of Wang~\cite{Wang}, building on earlier linear and quadratic refinements of Girish, Sinha, Tal and Wu~\cite{GSTW}. Here the statistic is an unknown correlation shared across all rows. We bound the coefficients of the probability of a decision on the retained rectangles as a function of correlation length. Symmetry of the scalar input tensor allows all pairings of certain vector indices to be averaged. The resulting factorial gain makes polynomial interpolation effective down to the required error. The two budgets must enter this estimate separately.

\section{Protocols at the three prices}\label{s:upper}

We use the standard bounds for Gaussian and chi-square tails. In particular a chi-square variable with k degrees of freedom differs from k by at most \(C(\sqrt{kL}+L)\) except with probability at most \(e^{-L}/100\) for an absolute C. All constants below may absorb integer roundings and fixed changes in these tail probabilities.

\subsection{A scalar question}

Bob sends the signs of m scalar observations. Define
\[
 V=m^{-1/2}\sum_{i=1}^m X_{i,\cdot}\sgn(Y_i),\qquad
 A=m^{-1/2}\sum_{i=1}^m |Y_i|,\qquad a_0=\sqrt{2/\pi}.
\]
View every row as a column vector in this sum. Under the null V is standard Gaussian. Under an alternative of length t, regression conditional on Y gives the component of V parallel to the true unit direction as \(t A+\sqrt{1-t^2}\,g\), with g standard normal. The perpendicular component is an independent standard Gaussian in dimension \(d-1\). The function A is 1-Lipschitz and has mean \(a_0\sqrt m\).
Thus for \(m=\lceil C S\rceil\) and C large, the test at \(\|V\|^2=d+C_1(\sqrt{dL}+L)\) has both errors at most \(e^{-L}\). Indeed the perpendicular squared norm is within \(O(\sqrt{dL}+L)\) of \(d-1\), while under the alternative the parallel component is at least \(a_0\tau\sqrt m-O(\sqrt L)\), with the stated tail control. Choose \(C_1\) before C. Alice returns the result in one bit. This works up to \(\tau=1\) and gives the upper bound of Theorem~\ref{t:edge}.

When \(L/\tau^2\lesssim q\lesssim S\) and \(L\lesssim d\), use \(m=\lceil C q\rceil\) instead. With probability at least \(1-e^{-L}/4\) under any alternative, the direction \(v=V/\|V\|\) satisfies
\[
             v^\top\rho\gtrsim
        \frac{t^2\sqrt m}{\sqrt d+t\sqrt m+\sqrt L}
                         \gtrsim \tau^2\sqrt{q/d}.
\]
For the first bound use the preceding tail estimates on both sides, and for the second use monotonicity in t and \(\tau^2 q\lesssim d\). Use a fixed direction at zero. Alice sends the signs of \(X_{i,\cdot}^\top v\) on \(\lceil C'R/q\rceil\) new rows. Conditional on training the average of their products with \(Y_i\) has expectation \(a_0 v^\top\rho\), zero under independence. Each summand has absolute standard Gaussian magnitude. A threshold at a sufficiently small constant times \(\tau^2\sqrt{q/d}\) gives both error bounds, by independence of the new rows and the subgaussian tail estimate.

\paragraph{A finite comparison.}
Take \(d=4096,\ \tau=1/4,\ m=65536\). For every \(N\ge m\) Alice sends one constant bit, Bob sends the first m scalar signs, and Alice sends the bit \(\1_{\{\|V\|^2>4608\}}\). Bob declares correlation exactly when that bit is one. The three fixed lengths sum to \(65538\) bits, below the \(44d=180224\) discussed in Section~1.

Under independence the false positive probability is at most \(8192/512^2=1/32\) by Chebyshev's inequality. For any direction and \(1/4\le t\le1\), the perpendicular squared norm has a chi-square law with 4095 degrees of freedom. It falls below 3583 with probability at most \(8190/512^2<1/32\). The parallel coordinate has mean \(256t\sqrt{2/\pi}>50\) and variance \(1-2t^2/\pi\le1\), so it is at most 33 with probability at most \(1/17^2\). Off both exceptions the squared norm exceeds \(3583+33^2=4672\). Thus the miss probability is at most \(1/32+1/289<1/16\). The direction enters only the analysis.

\subsection{When Bob is silent}

Suppose \(N\gtrsim S\). We show that \(O(N)\) samples and \(O(W+dR/(N+d))\) vector bits suffice.

\paragraph{At most d rows in the nominal budget.}
Take \(m=\lceil C S\rceil=O(d)\) fresh rows. Let \(B=XX^\top-dI_m\) on these rows and \(y=Y/\|Y\|\), with any unit fallback. A quarter-net of size at most \(9^m\), applied to the chi-square bound at exponent a sufficiently large multiple of \(m+L\), gives
\[
              \|B\|_{\op}\lesssim\sqrt{dm}+m,\qquad
              \|B\|_F\le C_2 m\sqrt d
\]
except with probability at most \(e^{-L}/8\). The second inequality uses \(\|B\|_F\le\sqrt m\|B\|_{\op}\). Under independence \(\|X^\top y\|^2\) is chi-square with d degrees of freedom. Under the alternative its distribution is the sum of an independent chi-square with \(d-1\) degrees of freedom and
\((t\|Y\|+\sqrt{1-t^2}\,g)^2\). Thus \(y^\top B y\) is at most \(m\tau^2/8\) under the null and at least \(m\tau^2/2\) under the alternative, each except with probability at most \(e^{-L}/4\). Use \(\|Y\|\ge0.95\sqrt m\), \(|g|\lesssim\sqrt L\), and increase C.

Alice scales B by \(1/(C_2m\sqrt d)\), adding a coordinate to give unit Frobenius norm. Bob extends \(yy^\top\) by zero. Alice sends the signs of inner products of her vector with independent public Gaussian vectors. Bob computes the corresponding signs for his own vector. The probability of disagreement is the angle divided by \(\pi\), by rotational invariance. Taking the cosine of \(\pi\) times the average disagreement recovers the normalized inner product to accuracy \(\tau^2/(16C_2\sqrt d)\) using \(O(R)\) bits, except with probability \(e^{-L}/4\), by Hoeffding. On overflow Alice sends a default message. Bob rescales and tests at \(m\tau^2/3\). Here \(R\lesssim dR/(N+d)\).

\paragraph{At least d rows and \(L\le d\).}
Put
\[
 n=\min(N,d/\tau^2),\qquad
 r=\min\{d,\lceil d^2 L/(n^2\tau^4)\rceil\}.
\]
We have \(n\gtrsim S,\ n\ge d,\ r\ge L\) and \(n\tau^2r/d\gtrsim\sqrt{rL}+L\). For the capped case \(r=d\) use \(n\gtrsim S\). Choose a public uniformly random orthonormal r-frame P with rows in \(\R^d\). For each fixed \(\rho\), except with probability at most \(e^{-L}/8\),
\[
                    \|P\rho\|^2\ge c r\|\rho\|^2/d .
\]
Indeed use a normalized standard d-dimensional Gaussian and bound the first r squared coordinates below by a sufficiently small multiple of r and the total above by a sufficiently large multiple of d. Since \(r\ge L\) these constants give the stated tails.

Use two independent groups of \(\lceil C n\rceil\) rows. Alice sends all r signs of \(PX_{i,\cdot}\) per row. In each group Bob forms the average \(U_j\) of \(Y_i\sgn(PX_{i,\cdot})\), of conditional mean \(w=a_0 P\rho\). Every unit projection of a summand has uniformly bounded subexponential norm by the Gaussian and Rademacher marginal tails, without assuming independence of the two factors. Conditional on P, Bernstein's inequality gives
\[
 |U_1^\top U_2-\|w\|^2|
       \lesssim \|w\|\sqrt{L/(Cn)}+
                          \frac{\sqrt{rL}+L}{Cn}
\]
except with probability \(e^{-L}/2\). For the two linear terms use the fixed direction w. For the cross term first bound \(\|U_1-w\|\lesssim\sqrt{(r+L)/(Cn)}\) by a half-net of size at most \(5^r\), then condition on the first group for the projection of \(U_2-w\). Here \(r,L\le n\). Taking C large gives a test at a small fixed multiple of \(r\tau^2/d\). The bit count is \(O(nr)=O(W+dR/(N+d))\), using \(n\le d/\tau^2\) and \(N\ge d\).

\paragraph{Higher confidence.}
If \(L>d\), use the same two independent groups with \(P=I_d\) and \(n=L/\tau^2\). The separation holds because \(n\tau^2=L\ge\sqrt{dL}\). The cost is of order W.

\subsection{Choosing the protocol}

Use Bob's signs and a one-bit reply if \(q\ge\epsilon S\), and the silent-Bob option if \(b\ge\eta W\) and \(b\ge\eta' dR/(N+d)\). Choose small positive cutoffs in the following order, depending on a. Suppose neither option applies.

If \(b<\eta W\), \eqref{e:scalar} and \eqref{e:product} imply \(q\gtrsim_a L/\tau^2\) and \(q(b+q)\gtrsim_a R\) for \(\eta\) small. Thus \(L\lesssim_a d\) and \(q^2\) is a sufficiently small multiple of R by taking \(\epsilon\) small, so \(bq\gtrsim_a R\). If \(N\ge d/\tau^2\) then \(Nq\gtrsim_a R\). Otherwise \(b(N+d)/(dR)\le2\eta\) and \eqref{e:supply} gives the same conclusion.

If \(b\ge\eta W\) but \(b<\eta' dR/(N+d)\), taking \(\eta'<\min(\eta,a/2)\) forces \(N<d/\tau^2\) and \(Nq\gtrsim_a R\). Hence \(q\gtrsim_a L/\tau^2\), \(bq\gtrsim_a R\) and again \(L\lesssim_a d\).
In both cases the learned direction protocol uses \(O_a(q)\) training samples and \(O_a(R/q)\) fresh samples, within all three budgets up to the claimed factors.

\section{A directional information bound}\label{s:transport}

Use natural logarithms for information. Write \(\gamma\) for a standard Gaussian law of the relevant dimension. We first record the transport estimates used at several points below.

\begin{lemma}\label{l:move}
If \(\nu\le e^a\gamma\), there is a coupling of \(G\sim\gamma\) and \(U\sim\nu\) with
\[
 \E\exp(\|U-G\|^2/8)\le e^{a/2},\qquad
 \E\|U-G\|^2\le2\KL(\nu\Vert\gamma).
\]
\end{lemma}
\begin{proof}
The second estimate is the Gaussian transport entropy bound. We recall a triangular transport proof giving both estimates. For a smooth positive Gaussian regularization of the target, use successive conditional increasing quantile maps T. With standard density \(\phi\) and target density \(r\phi\),
\(r(Tx)\phi(Tx)\det DT(x)=\phi(x)\).
The map \(T_s=(1-s)I+sT\), \(0<s<1\), is triangular increasing with \(\det DT_s\ge(\det DT)^s\), by the scalar arithmetic-geometric mean inequality on its diagonal. Integrating the Gaussian density under this change of variables gives
\[
  \E\exp\!\left(\frac{s(1-s)}2\|T(G)-G\|^2-s\ln r(T(G))\right)\le1 .
\]
Use \(s=1/2\) and the density bound for the first assertion, then Jensen and \(s\downarrow0\) for the second. Specifically regularize the target by replacing a draw U with \(tU+\sqrt{1-t^2}G'\) for independent standard \(G'\) and \(0<t<1\). Domination and the entropy upper bound persist by Gaussian invariance and data processing. Smooth positive densities and all required marginal densities follow from Gaussian convolution. A weakly convergent subsequence of the tight couplings as \(t\uparrow1\) suffices by lower semicontinuity.
\end{proof}

Fix all original coins. Let T consist of the transcript before Bob's local decision. Each leaf under the null is a rectangle and the inputs are conditionally independent there. At fixed Y at most \(2^b\) transcripts are possible, and at fixed X at most \(2^q\). In particular
\[
 I_0(T;X)\le I_0(T;X\mid Y)\le b\ln2,\qquad
 I_0(T;Y)\le I_0(T;Y\mid X)\le q\ln2.
\]

\begin{lemma}\label{l:col}
For \(0\le\tau<1\), writing \(X_j\) for column j, at fixed original coins we have
\[
 \KL(P^0_{T,Y}\Vert P^{\tau e_j}_{T,Y})
       \le\frac{2\tau^2}{1-\tau^2}\,I_0(T;X_j,Y).
\]
\end{lemma}
\begin{proof}
Write \(\ell(x,y)\) for the likelihood of a standard Gaussian pair with cross covariance \(\tau I\) relative to the independent pair. At a null leaf t let \(A_t,B_t\) denote the conditional laws of \(X_j,Y\). The other columns are integrated out. The likelihood of the view \((t,y)\) is \(\int\ell(x,y)\,dA_t(x)\). For any coupling \(\pi\) of \(A_t,B_t\) of finite mutual information, conditional Jensen gives
\[
   -\E_{B_t}\ln\int\ell(x,Y)\,dA_t(x)
       \le I_\pi(x;y)-\E_\pi\ln\ell(x,y).
\]
Take a standard pair \(G,H\) of correlation \(\tau\) and use the two kernels of Lemma~\ref{l:move} separately on G and H, with independent auxiliary randomness, giving \(x=G+u,\ y=H+v\). The target marginal density ratios are bounded by the inverse leaf probability. Data processing bounds the mutual information by \(I(G;H)=\E\ln\ell(G,H)\). The linear displacement terms cancel by regression conditional on G or H, leaving
\[
  \frac{\tau}{1-\tau^2}
       \left(\frac{\tau}2\E(\|u\|^2+\|v\|^2)-\E u^\top v\right).
\]
The absolute centered cross moment is at most
\(\tau(\E\|u\|^2\E\|v\|^2)^{1/2}\):
take conditional expectations given the respective Gaussian inputs, and use orthogonality of Hermite polynomials and contraction by \(\tau^j\) at every degree \(j\ge1\).
The product of the means sums to zero over null leaves, since those means are the two posterior means, the posterior factors, and the original inputs are independent. Average and apply the second estimate of Lemma~\ref{l:move}. The sum of the two conditional entropy costs averages to \(I_0(T;X_j,Y)\).
\end{proof}

Under the null the columns are independent conditional on Y. Thus
\[
 \sum_j I_0(T;X_j,Y)\le d I_0(T;Y)+ I_0(T;X\mid Y)
                                    \le (dq+b)\ln2.
\]
For \(0<\tau\le1/2\), include the original coins in the view by averaging the divergences of Lemma~\ref{l:col} before applying data processing. Bob's decision has divergence at least \(cL\) in the indicated direction for each alternative, by the binary formula and \(L\ge\ln3\). This proves \eqref{e:scalar}. For every \(0<\tau\le1\) we also have \(b\ge1\), since the scalar marginal never changes.

\section{Information from a finite sample}\label{s:sample}

Throughout this section \(0<\tau\le1/2\). We use the entire transcript partition here, before any of the restrictions in Section~\ref{s:cells}.

A fixed known direction gives \(L\lesssim N\tau^2\) by binary data processing, since the alternative divergence from independence on the full sample is \(-N\ln(1-\tau^2)/2\). If \(N\ge c_0d/\tau^2\) for a fixed small \(c_0>0\), this also gives \(N\gtrsim S\), and \eqref{e:supply} follows from \eqref{e:scalar}. We henceforth assume
\[
                  N<c_0 d/\tau^2,\qquad L\lesssim c_0d .
\]
All constants in this part can be taken uniform as \(c_0\) decreases.

\subsection{Two comparison laws}

Put \(\lambda=(5\tau/4)^2\). Under Q first draw \(\theta\sim\N(0,\lambda I_d/d)\) independently of X and use \(Y=X\theta+\sqrt{1-\lambda}\,Z\). Thus
\[
   Y\mid X\sim\N(0,S_X),\qquad S_X=I+\lambda(XX^\top/d-I),\qquad
   A_X=S_X^{-1}.
\]
Let P be the product of the two Q marginals. In either law Y has the distribution of \(sG\), where \(s^2=1-\lambda+\|\theta\|^2\) and G is an independent standard Gaussian. Both covariance representations have a fixed positive variance floor.

Let T now include original coins and the decision. A valid test satisfies
\begin{equation}\label{e:separation}
                     \KL(P_T\Vert Q_T)\gtrsim L .
\end{equation}
Indeed \(\KL(P_Y\Vert\gamma)\lesssim N\E(s^2-1)^2\lesssim N\lambda^2/d\) by convexity and the Gaussian variance formula. Thus under P the null decision has probability at least \(1-e^{-L}-.01\), by Pinsker for small \(c_0\). Except with probability \(e^{-5L}\), the draw of \(\theta\) satisfies
\[
            |\|\theta\|^2-\lambda|\le C_1\lambda\sqrt{L/d}
\]
by chi-square concentration. Choose \(C_1\) first and then \(c_0\) small enough that \(\tau\le\|\theta\|\le\min(2\tau,3/4)\) there. For such a draw the true experiment at \(\rho=\theta\) differs from Q conditional on this draw only by its residual variance. The second moment under that true alternative of the conditional Q likelihood ratio is
\[
 \left[1-\left(\frac{1-\lambda}{1-\|\theta\|^2}-1\right)^2\right]^{-N/2}
        \le \exp(C N\lambda^2 L/d).
\]
This follows by integrating the squared Gaussian density ratio at equal means. Cauchy--Schwarz bounds the null decision probability under Q by \(e^{-5L}+e^{-.49L}\) after decreasing \(c_0\). These probabilities are separated even at \(L=\ln3\). The binary divergence proves \eqref{e:separation}.

Since \(\E_P YY^\top=I\),
\begin{align*}
 \KL(P\Vert Q)
 &=\KL(P_Y\Vert\gamma)+
      \E_X\KL\big(\gamma\Vert\N(0,S_X)\big)\\
 &\lesssim \lambda^2 N^2/d .
\end{align*}
Here \(\E\|XX^\top/d-I\|_F^2=N(N+1)/d\), and the covariance eigenvalues are bounded below. This proves the remaining sample lower bound in \eqref{e:sample}.

\subsection{Moving the marginals separately}

For square-integrable functions \(f(X),g(Y)\) in the same finite-dimensional Hilbert space,
\begin{equation}\label{e:maximal}
 |(\E_Q-\E_P)\langle f(X),g(Y)\rangle|
                  \lesssim\frac{\lambda}{\sqrt d}\|f\|_2\|g\|_2 .
\end{equation}
To prove this, condition on \(r=\|\theta\|\). Write \(U=\theta/r\), uniform on the sphere. At fixed U the standardized input \(Y/s\) is a standard Gaussian correlated by \(r/s\) with \(XU\). A degree j Hermite coefficient tensor of \(g(s\,\cdot)\) maps under conditional expectation given X into Gaussian matrix chaos by tensoring its row indices with \(U^{\otimes j}\) and multiplying by \((r/s)^j\), as seen from the Gaussian generating function. Averaging kills odd levels. At positive even levels the added tensor has squared norm \(\E(U^\top U')^j\le1/d\) for an independent copy \(U'\). The constant level contributes nothing to the difference since X is independent of r. Orthogonality and Cauchy--Schwarz over r, using \(\E r^4\le3\lambda^2\), prove \eqref{e:maximal}.

Fix original coins. Select a leaf \(J=C\times D\), including the decision, with its P probability \(p_Cp_D\), independently of a new draw of \((X,Y)\) from P or Q. Use \(\E_J\) for this averaging. Write \(a=-\ln p_C,\ e=-\ln p_D,\ B=b+1,\ F=q+1\).
Their fixed positive moments satisfy \(\|a\|_j\lesssim_j B,\ \|e\|_j\lesssim_j F\). Indeed conditional on Y at most \(2^b\) leaves have positive probability, each exactly the corresponding \(p_C\). Hence \(\prob(a>b\ln2+t)\le e^{-t}\), with the analogous bound using \(q+1\) on the other side.

At each leaf use separate kernels taking X and Y to \(X'\sim P_X(\cdot\mid C)\) and \(Y'\sim P_Y(\cdot\mid D)\). Use independent auxiliary randomizations and identical kernels under both laws. For every fixed positive integer j we can arrange
\begin{equation}\label{e:displace}
  \E_J\E\|X'-X\|_F^j\lesssim_j B^{j/2},\qquad
  \E_J\E\|Y'-Y\|^j\lesssim_j F^{j/2}.
\end{equation}
For X apply Lemma~\ref{l:move} at fixed J, yielding moment scale \(\sqrt{1+a}\). For Y use independent standard Gaussians \(g,G\) with \(Y=s(g)G\) and \(s(g)^2=1-\lambda+\lambda\|g\|^2/d\). Transport the pair into the preimage of D. Implement this kernel from Y alone, drawing the latent variables under their marginal conditional law given Y, without access to X. Thus under Q it is still a kernel from Y. We have
\[
       \|Y'-Y\|\le s(g)\|G'-G\|+\sqrt{\lambda/d}\|g'-g\|\|G'\|.
\]
Averaging over leaves restores the original marginal of the primed latent pair by completeness of the partition. Thus \(\|G'\|\) has moments on scale \(\sqrt N\). Use H\"older, \(N\lambda/d\lesssim1\) and Lemma~\ref{l:move} to obtain \eqref{e:displace}.

Let \(W_Y=YY^\top,\ \Delta A=A_{X'}-A_X,\ \Delta W=W_{Y'}-W_Y\). Then
\begin{equation}\label{e:diff}
 \E_J\E\|\Delta A\|_F^2\lesssim\frac{\lambda^2(N+d)B}{d^2},
 \qquad \E_J\E\|\Delta W\|_F^2\lesssim NF .
\end{equation}
For the first inequality use the inverse difference identity, the variance floor and
\[
 \|S_{X'}-S_X\|_F\le(\lambda/d)
     (\|X'\|_{\op}+\|X\|_{\op})\|X'-X\|_F .
\]
After averaging, both operator norms have fourth moments on scale \(\sqrt N+\sqrt d\), by Gaussian nets. The second bound follows similarly using the two vector lengths.

\subsection{Three terms in the likelihood difference}

Set \(\ell=\ln(dQ/dP)\). At a fixed leaf
\[
       \ln\frac{Q(J)}{P(J)}
        =\ln \E_P\exp\ell(X',Y')
        \ge \E_Q[\ell(X',Y')-\ell(X,Y)].
\]
The equality uses the product law at the input of the kernels. The inequality changes the original draw to Q and applies Jensen, keeping the same kernels. The primed draw under Q need not be Q conditional on J. All log densities are integrable by the variance floor, finite moments and a Gaussian lower bound for the Y density from a bounded interval of scales of positive mass.

The mixed part of \(\ell\) is \(-A_X:W_Y/2\), with the colon denoting Frobenius inner product. Single-input differences vanish after averaging J. We bound the negative of the right side in three parts.

\paragraph{Change in X.}
Condition on \(X,X'\). With the log determinant included this part is
\[
 \E_J\E\KL\big(\N(0,S_X)\Vert\N(0,S_{X'})\big)
     \lesssim \E_J\E\|S_X-S_{X'}\|_F^2
     \lesssim \lambda^2(N+d)B/d^2 .
\]
The log determinant differences cancel on averaging. The Hessian of negative log determinant is uniformly bounded along the segment by the variance floor.

\paragraph{Simultaneous change.}
The average of \(\Delta A:\Delta W\) under P is zero. The term with both primes averages to the expectation under the original product by the complete partition. The two single-prime terms give the same expectation by marginal averaging. Thus we can subtract the P expectation before applying \eqref{e:maximal} to the two conditional expectations of the differences, at each leaf. Jensen, \eqref{e:diff} and Cauchy--Schwarz over J bound the cost by
\[
 \frac{C\lambda}{\sqrt d}
       \left(\frac{\lambda^2(N+d)B}{d^2}\right)^{1/2}\sqrt{NF}
      \lesssim \frac{\lambda^2(N+d)B}{d^2}+\frac{\lambda^2NF}d .
\]

\paragraph{Change in Y.}
Row rotation invariance gives
\[
 \E_Q[A_X\mid Y]=h(Y)P_Y^\parallel+k(Y)P_Y^\perp ,
\]
with projections onto the line through Y and its orthogonal complement. Differentiating the marginal Gaussian mixture density in the two representations, its negative log gradient is both \(\E_Q[A_X\mid Y]Y\) and \(\E[s^{-2}\mid Y]Y\). Differentiation follows from the variance floor. Thus \(h=\E[s^{-2}\mid Y]\) and \(\|h-1\|_2\lesssim\lambda/\sqrt d\). If \(N>1\) we have
\[
            \|k-h\|_2\lesssim\lambda/\sqrt d+\lambda^2 N/d.
\]
Indeed put \(D_0=XX^\top/d-I\), so \(A_X-I=-\lambda D_0+\lambda^2 D_0^2 A_X\). The normalized trace of \(D_0\) has standard deviation \(\sqrt{2/(Nd)}\), and that of \(D_0^2\) has second norm \(O(N/d)\), by summing the squared entries with individual second norms \(O(1/d)\) from Gaussian fourth moments. Now take conditional traces and use \(N/(N-1)\le2\).

In \(\E_J\E_Q A_X:\Delta W\) the identity contribution cancels. Up to an absolute factor it remains to bound the expected absolute values of
\[
 (h-1)(\|Y'\|^2-\|Y\|^2),\qquad
 (k-h)\|P_Y^\perp(Y'-Y)\|^2 .
\]
Omit the second for \(N=1\). By \eqref{e:displace} and H\"older the bound is
\[
 C\left[\lambda\sqrt{NF/d}
       +(\lambda/\sqrt d+\lambda^2 N/d)\min(F,N)\right].
\]
Here the alternative bound N comes directly from the fourth moments of both lengths. This is \(O(\sqrt U+U)\) for \(U=\lambda^2 NF/d\).

Combining the three bounds and averaging coins in \eqref{e:separation} gives
\[
              L\lesssim\lambda^2(N+d)B/d^2+U+\sqrt U.
\]
Because \(L\ge\ln3\) the square root can be removed by changing the constant. We have \(B\le2b\), and the contribution from the extra unit in \(F=q+1\) is absorbed using \(N\tau^4/d<c_0\tau^2\) and taking \(c_0\) small. This proves \eqref{e:supply}.

\section{Refining a transcript under independence}\label{s:cells}

We turn to \eqref{e:product} and Theorem~\ref{t:edge}. In the remaining sections P is the original null law. We first give a refinement of any fixed deterministic protocol. The extra disclosures are only for the proof. A difficulty is that the last jump of a conditional mean can be very large even when all earlier conditional distributions have bounded covariance. We control products involving such last jumps by revealing one raw input in the analysis.

Let \(k_X,k_Y\) be integer bit allowances for the two sides, including the output bit on the Y side, with \(1\le k_Y\le k_X\le dk_Y\). Put \(B=C_0k_X,\ Q=C_0k_Y\) for a sufficiently large absolute even integer \(C_0\). These are numerical parameters, unrelated to the comparison laws of Section~\ref{s:sample}. In the remainder, matrix and tensor norms without subscripts are Euclidean norms of their entries. At each rectangle define
\[
 A=(XX^\top-dI)/\sqrt d,\qquad H=YY^\top-I,
 \qquad M=\E X,\quad \mu=\E Y,\quad a=\E A,\quad h=\E H
\]
with expectations conditional on that rectangle under P.

\begin{lemma}\label{l:clean}
We can refine and retain disjoint rectangles of total null probability at least \(0.97\), each contained in a constant-decision leaf, allowing \(k_Y\) extra rows ignored by the actual protocol. For each fixed \(\rho\) these rows are independent of each other and of the original sample, with that same parameter. For each retained \(C\times D\),
\begin{align}
 -\ln P_X(C)&\le2B,\qquad -\ln P_Y(D)\le2Q,\qquad
       \|M\|\lesssim\sqrt B,\quad \|\mu\|\asymp\sqrt Q,\label{e:basic}\\
 \|M^\top\mu\|&\lesssim\sqrt{dQ},\qquad
              |\mu^\top a\mu|\lesssim\sqrt{BQ}.\label{e:cross}
\end{align}
For \(j\ge2\), each unit linear projection of either centered input has \(L^j\) norm \(O(\sqrt j)\). With \(X_0=X-M\), any test by a matrix of norm one on
\((X_0X_0^\top-\E X_0X_0^\top)/\sqrt d\)
has \(L^j\) norm \(O(\sqrt j+j/\sqrt d)\).
\end{lemma}

\subsection{A stopping procedure}

Before adding the extra rows, track the two side costs \(s_X,s_Y\), the negative logarithms of their restricted Gaussian probabilities. A path stops at an \emph{exit} as soon as \(s_X\ge B\) or \(s_Y\ge Q\), even during refinement or at the last original bit. Keep exits as leaves of the stopped tree for expectations, but never retain them in Lemma~\ref{l:clean}. Subject to this stopping rule, after each original bit refine the speaking side only until it satisfies the following tail tests. Initially both Gaussian inputs satisfy them.

Write W for that side in standard vector coordinates, m for its conditional mean and V for its conditional covariance. Set \(r=d\) on the X side and \(r=1\) on the Y side. Require upper tails at most \(e^{-t^2/J_1}\) for all unit projections of \(W-m\) and \(t\ge J_1\). Next require tails at most \(e^{-\psi(t)/J_2}\), \(\psi(t)=\min(t^2,t\sqrt r)\), for \(t\ge J_2\) on
\[
                 (W-m)^\top T(W-m)-\tr(TV),
 \qquad T=I_r\otimes U/\sqrt r
\]
in column order, for symmetric U of Frobenius norm one. Include both signs. At a failure split off the upper tail, or the upper half by probability when the tail is larger. Always check linear tests first after a split. Use the first violation in fixed countable dense lists. Nonconstant linear and quadratic tests are atomless on a positive-mass Gaussian restriction, so strict violations are detected. Call a side regular when both tests hold. Integrating these tails gives the stated moments. The thresholds \(J_1,J_2\) are fixed absolute constants, chosen in that order.

For a side of cost s the entropy comparison with the Gaussian matching its first two moments gives
\begin{equation}\label{e:cov}
            \|m\|^2+\tr(V-I-\log V)\le2s.
\end{equation}
After the linear tests hold, \(V\preceq C_{J_1}I\) and \(\|V-I\|\lesssim_{J_1}\sqrt s\). In general the part of \(V-I\) with covariance eigenvalues above two has nuclear norm \(O(s)\), and the remainder has Frobenius norm \(O(\sqrt s)\). Normalized partial trace over the r column blocks maps the Frobenius norm to itself with norm one. Its bound from nuclear to Frobenius norm is \(1/\sqrt r\) by duality. In particular
\begin{equation}\label{e:rough}
       \|a\|\lesssim\sqrt{s_X}+s_X/\sqrt d,\qquad
       \|h\|\lesssim\sqrt{s_Y}+s_Y .
\end{equation}
On linearly regular sides, \(\|a-MM^\top/\sqrt d\|\lesssim\sqrt{s_X}\) and \(\|h-\mu\mu^\top\|\lesssim\sqrt{s_Y}\).

\paragraph{Expected cost.}
For a split with smaller mass fraction p, its expected cost is binary entropy, at most \(p(1+\ln(1/p))\). At a linear violation this is at most \(2pt^2/J_1\), while the expected squared mean increment is at least \(pt^2\). At a quadratic violation the entropy is at most \(2p\psi(t)/J_2\). To bound these latter costs use the nonnegative convex potential
\[
       F(V)=\tr((V-I)/2-\log((I+V)/2)).
\]
It is bounded by the covariance term in \eqref{e:cov} and its gradient has bounded operator norm. The remainder after subtracting its tangent at V for a change to \(V'\) is
\[
       G=\tr(R_0-I-\log R_0),\qquad
       R_0=(I+V)^{-1/2}(I+V')(I+V)^{-1/2}.
\]
When the parent passes the linear tests, \(G\gtrsim_{J_1}\sum_i\min(\sigma_i^2,\sigma_i)\) for the singular values of \(V'-V\), by scalar comparison and the bounded congruence from \(R_0-I\).
On the small branch
\[
 t\le\tr(T(V'-V))+\Delta m^\top T\Delta m
 \lesssim_{J_1}\sqrt G+G/\sqrt r+\|\Delta m\|^2/\sqrt r .
\]
Here we used Frobenius duality on singular values at most one and operator duality on the rest. Hence \(\psi(t)\lesssim_{J_1}G+\|\Delta m\|^2\).

For any transition, conditional on the parent,
\(\E(V'-V)=-\E\Delta m\Delta m^\top\).
The expected sum of G over a side is bounded by the expected terminal potential plus the expected sum of squared mean increments. The latter equals the terminal second moment by martingale orthogonality. Both are \(O(\E s_{\rm end})\) by \eqref{e:cov}. Apply this first on any finite truncation. Take \(J_1\) large and then \(J_2\) large to absorb both auxiliary costs. Original bits cost at most their count times \(\ln2\) in expectation. We obtain \(\E s_X\lesssim k_X\) and \(\E s_Y\lesssim k_Y\) at termination. Changes to the opposite side do not affect these estimates.

\paragraph{Termination and overshoots.}
Let K denote the side's cutoff. Before crossing K, no violating linear test can have \(t>C\sqrt K\) by \eqref{e:cov}, Gaussian tails and the conditional density bound \(e^K\). For a quadratic test, under the unrestricted Gaussian its centered quadratic part has tail \(2e^{-c\psi(t)}\) by diagonalization, and the translation adds a centered linear part of standard deviation at most \(2\sqrt{2K/r}\). The change of center is \(O(\sqrt K+K/\sqrt r)\), by the covariance split following \eqref{e:cov} and the mean bound. For \(t>C(\sqrt K+K/\sqrt r)\), both exponents absorb K and dominate a fixed multiple of \(\psi(t)\). This rules out a violation there. Thus at every auxiliary split the smaller fraction is at least \(e^{-C'K}\). Neither child has fraction greater than \(1-e^{-C'K}\), so no path can remain below both cutoffs indefinitely.

Auxiliary overshoots are bounded by a constant times K. An original bit has conditional probability at most \(2e^{-x}\) of an increment greater than x. A union bound over that side's original bits shows, for fixed j and a sufficiently large \(C_2\),
\begin{equation}\label{e:overshoot}
 \E(1+s_{\rm end})^j\lesssim_j K^j,\qquad
 \E[(1+s_{\rm end})^j\1_{\{s_{\rm end}>C_2K\}}]\lesssim_j e^{-cK}.
\end{equation}
Taking \(C_0\) large bounds the probability of any cutoff exit by \(0.01\). We keep those exits in the next moment calculations.

\subsection{Crossed posterior means}

For conditional means \(u,v\) of features from opposite sides, their scalar pairing is a martingale, since only one side changes at a time. Write U for the conditional covariance of the feature producing u. Tracking \(v^\top Uv\) gives the identity
\[
 \E\sum_{u\text{ changes}}(\Delta u^\top v)^2
     +\E[v_{\rm end}^\top U_{\rm end}v_{\rm end}]
 =v_0^\top U_0 v_0+
          \E\sum_{v\text{ changes}}\Delta v^\top U\Delta v .
\]
All unmarked values are before each jump. At a u change use total covariance, and at a v change use the martingale property of v. The side opposite each jump is regular. Indeed both sides are regular before each original bit, and only the speaker's side is refined before the next original bit. This argument includes the jump causing an exit, whatever the resulting law on the jumping side.

Apply the identity column by column to \(M^\top\mu\), in both orders. Linear covariances on a regular side are bounded. Martingale orthogonality gives at termination
\[
 \E\|M^\top\mu\|^2\lesssim
           d\E\sum\|\Delta\mu\|^2+\E\sum\|\Delta M\|^2\lesssim dQ+B .
\]
In the filtration additionally revealing X from the outset, \(\mu\) remains a martingale by the rectangle property. Thus
\[
 \E\|X^\top\mu\|^2=\E\sum\|X^\top\Delta\mu\|^2
 \lesssim d\E\sum\|\Delta\mu\|^2+\E\sum\|M^\top\Delta\mu\|^2
 \lesssim dQ+B .
\]
At each such jump X has its pre-jump conditional law given the jump in the original tree, and the last sum is part of the variation of \(M^\top\mu\). Revealing Y instead gives \(\E\|M^\top Y\|^2\lesssim dQ+B\).

At a terminal node couple the restricted X to an unrestricted standard G by Lemma~\ref{l:move}, and write \(u=X-G\). Conditional expectations at this node give
\[
             \sqrt d\,a\mu=\E[uX^\top\mu]+\E[Gu^\top\mu].
\]
Test the second term against a unit vector v and use \(\E\|G^\top v\|^2=d\). Hence
\[
 \|a\mu\|^2\lesssim s_X(\E\|X^\top\mu\|^2/d+\|\mu\|^2),\qquad
 \|hM\|^2\lesssim s_Y(\E\|Y^\top M\|^2+\|M\|^2).
\]
The second follows by the same coupling on Y, testing the matrix against a unit Frobenius test. On averaging the first bound truncate \(s_X\) at \(C_2B\), and for the second truncate \(s_Y\) at \(C_2Q\). On overshoots use \eqref{e:rough} and Cauchy--Schwarz with \eqref{e:overshoot}. For example the first discarded expectation is bounded by a constant times
\(\E[(s_X+s_X^2)s_Y\1_{\{s_X>C_2 B\}}]\lesssim e^{-cB}Q\).
Thus at termination
\[
 \E\|a\mu\|^2\lesssim BQ,\quad
 \E\|hM\|^2\lesssim Q(dQ+B),\quad
 \E\|a\|^2\lesssim B+B^2/d,\quad \E\|h\|^2\lesssim Q^2 ,
\]
using \(Q\le B\le dQ\).

On a regular side, expansion about the conditional mean gives for any symmetric U
\[
 \Var(U:A)\lesssim\|U\|^2+\|UM\|^2/d,\qquad
 \Var(U:H)\lesssim\|U\|^2+\|U\mu\|^2.
\]
Apply the crossed identity in both orders to \(a:h\). Its terminal second moment is bounded by a constant times
\[
 \E\sum\bigl(\|\Delta a\|^2+\|\Delta h\|^2+
       \|(\Delta h)M\|^2/d+\|(\Delta a)\mu\|^2\bigr)\lesssim BQ .
\]
The latter two sums come from the variations of \(hM\) and \(a\mu\). These second moments are for the entire stopped tree. Apply Markov's inequality to \(\|M^\top\mu\|^2\) and \((a:h)^2\), allowing probability \(0.01\) for each exception under P. Off their union,
\[
            \|M^\top\mu\|\lesssim\sqrt{dQ},\qquad
            |a:h|\lesssim\sqrt{BQ}.
\]
Here we used \(B\le dQ\).

Now remove the exits as well. This leaves probability at least \(0.97\), without conditioning any martingale estimate on survival. Each remaining leaf is a completed decision with two regular sides and \(s_X<B,\ s_Y<Q\). Put \(D_Y=h-\mu\mu^\top\). The linear tests bound \(\|D_Y\|_{\op}\) by a constant, and \eqref{e:cov} controls the two centered covariance defects as above. Thus on these leaves
\[
\begin{aligned}
 |a:h-\mu^\top a\mu|=|a:D_Y|
 &\le \|a-MM^\top/\sqrt d\|\,\|D_Y\|
       +\frac{\|M\|^2}{\sqrt d}\,\|D_Y\|_{\op}\\
 &\lesssim \sqrt{s_Xs_Y}+s_X/\sqrt d
 \lesssim\sqrt{BQ}.
\end{aligned}
\]
This gives \eqref{e:cross}. The cost restrictions matter even when the tail tests pass, since the tests center the inputs and do not control a large mean on an exit.

\subsection{A nonzero scalar mean}

Append \(k_Y\) unused rows under each law. When averaging over directions, use one common direction for all original and additional rows. Subdivide each retained rectangle by all sign patterns of the new Y coordinates, keeping every child. This preserves total null mass. Under the null the subdivision adds \(2k_Y/\pi\) to \(\|\mu\|^2\), with no change to the products in \eqref{e:cross} since the new rows of M and new blocks of a vanish. The X cost is unchanged and the Y cost is now less than \(Q+k_Y\ln2\le2Q\). The stopping rule has ended. The old mean bounds from \eqref{e:cov} and \(Q=C_0k_Y\) give \eqref{e:basic}. Independent centered half-normal variables preserve the linear bounds.
For the new X quadratic tests the only additional issue is an off-diagonal block. Conditional on the original centered \(X_0\), its test by a rectangular unit matrix D is Gaussian with standard deviation at most \(C\|DX_0\|/\sqrt d\). The linear subgaussian bounds give
\(\|\|DX_0\|\|_j\lesssim\sqrt d+\sqrt j\).
Indeed integrate the centered linear moment generating bound against an independent standard Gaussian matrix to obtain \(\E\exp(c\|DX_0\|^2)\le e^{Cd}\), using \(\|D\|_{\op}\le1\) and \(\|D\|=1\) in the Gaussian determinant formula. This gives the desired \(O(\sqrt j+j/\sqrt d)\) bound on the test. The new diagonal block has the ordinary centered Gaussian quadratic bound. This completes Lemma~\ref{l:clean}.

\section{A polynomial for the retained leaves}\label{s:coef}

Under \(P_r\) the parameter is \(rU\) with U an independent uniform direction and \(0\le r\le1\). Thus \(P_0=P\). We estimate probabilities of the same rectangles for all r, after one further restriction independent of r. The Hermite tensors use the normalization
\[
 e^{\langle t,x\rangle-\|t\|^2/2}
     =\sum_{j\ge0}\langle t^{\otimes j},\He_j(x)\rangle/j!.
\]
We first isolate an estimate for a translated Gaussian. The translations and weights in the proof need not be independent.

\begin{lemma}\label{l:weight}
Suppose \(W=g+e\) on a coupling with g standard Gaussian and
\(\E\exp(c\|e\|^2)\le\exp(CK)\). Suppose every unit projection of W has \(L^p\) norm at most \(C\sqrt p\) for \(2\le p\le32m\), where \(1\le m\le K\).
Let \(m,z,f\) be integers with \(0\le f\le z\le m\). For any strongly measurable Hilbert space valued weight w with \(\E\|w\|^4<\infty\),
\[
           \|\E[w\otimes\He_z(W)]\|
             \le C_1^m\big\|\|w\|\big\|_4(mK)^{z/4}.
\]
If \(\E\|w\|^8<\infty\) and f slots are contracted with specified fixed unit directions, the bound becomes
\[
           C_1^m\big\|\|w\|\big\|_8\,m^{f/2}(mK)^{(z-f)/4}.
\]
The constant depends only on the hypotheses.
\end{lemma}
\begin{proof}
Use Hermite translation. For \(t+u=z\) put
\(F=\E[w\otimes e^{\otimes t}\otimes\He_u(g)]\).
With \(\xi\) an independent standard Gaussian and \(\eta>0\) a sufficiently small constant, write \(V=\eta e+\xi\). Denote by \(F_V\) the contraction of the t slots of F against \(\He_t(V)\). Then
\[
              \eta^t\|F\|^2
                 =\E\langle w\otimes\He_u(g),F_V\rangle .
\]
We claim
\[
 \big\|\|F_V\|\big\|_4\le\sqrt{u!}\,\big\|\|w\|\big\|_4
                                        (C_2\sqrt{mK})^t .
\]
Use an independent copy \(w',e',g'\) in F. At fixed V, Gaussian Bessel in \(g'\) gives \(\sqrt{u!}\) times the second norm of
\(w'\langle\He_t(V),(e')^{\otimes t}\rangle\).
Take fourth norms over V by Minkowski. For fixed \(e'\) the scalar contraction has fourth norm at most \((C_2\sqrt m\|e'\|)^t\), by the univariate Hermite formula and the projection bounds on \(e=W-g\). H\"older over the copy and \(\big\|\|e'\|\big\|_{4t}\lesssim\sqrt K\) prove the claim. Omit factors with exponent zero.

Now contract \(F_V/\|F_V\|\), zero at zero, with \(\He_u(g)\) on its remaining u slots. Its second norm is at most \((C_3\sqrt K)^u\). To see this, under a reference law with V standard and independent of g the \(L^p\) norm is at most \(\sqrt{u!}(p-1)^{u/2}\) for \(p\ge2\), by Gaussian hypercontractivity at fixed V and the triangle inequality on squared coordinates. The actual joint density ratio has second moment at most \(\E\exp(\eta^2\|e\|^2)\le e^{CK}\), by conditional Jensen for Gaussian translation given g. For \(u>0\), Cauchy--Schwarz on a moment of order \(2+K/u\) and taking roots give the stated second norm, and \(u=0\) is immediate. Apply H\"older with exponents \(4,4,2\) in the identity for F. Taking square roots, using \(\sqrt{u!}\le m^{u/2}\) and summing the translated terms proves the first assertion.

For the second separate the span of the designated directions from its orthogonal complement. At least f slots in each surviving term lie in the span. In dimension at most m the degree j Hermite there has eighth norm of its length at most \(C_4^m m^{j/2}\). Indeed use \(\He_j(x)=\E_\xi(x+i\xi)^{\otimes j}\) with independent standard Gaussian \(\xi\). A half-net of size at most \(5^m\) bounds the \(8m\)-th length moment to the power \(1/(8m)\) by \(O(\sqrt m)\). Factor the Hermites across orthogonal spaces and absorb the span part into the weight on the complement. Apply H\"older and the first bound. Extra slots in the span can only improve this estimate since \(m\le K\).
\end{proof}

A law dominated by \(e^{CK}\) times standard Gaussian measure has the coupling in Lemma~\ref{l:weight} by Lemma~\ref{l:move}. This remains true after adding any shift of length \(O(\sqrt K)\), possibly random and dependent, by coupling first and then drawing all further variables conditionally.

\subsection{Likelihood coefficients}

Use only the rectangles retained by Lemma~\ref{l:clean}, including the subdivision by the new signs. On such a \(C\times D\) put \(v=\mu/\|\mu\|\), \(\zeta=X^\top v\) and \(\Delta=(\|\zeta\|^2-d)/\sqrt d\).
Write Z for the remaining sample rows of X in orthogonal coordinates perpendicular to v, and \(M_\perp=\E_C Z\). In this section Z denotes those rows, not the original independent noise. Before restriction \(\zeta,Z\) are independent standard Gaussians. By \eqref{e:cross},
\begin{equation}\label{e:zeta}
 \|\E_C\zeta\|\lesssim\sqrt d,\quad
 |\E_C\Delta|\lesssim\sqrt{B/Q},\quad
 \|\Delta-\E_C\Delta\|_{L^p(C)}\lesssim\sqrt p\quad(2\le p\le32d).
\end{equation}
Indeed \(\E_C\zeta=M^\top\mu/\|\mu\|\) and
\(\E_C\Delta=\mu^\top a\mu/\|\mu\|^2\). For the third estimate expand about the posterior mean and use both moment bounds of Lemma~\ref{l:clean}. Restrict to \(C'=C\cap\{\|\zeta\|\le D_0\sqrt d\}\) for a sufficiently large absolute \(D_0\). Since \(B/Q\le d\), this loses at most \(0.01\) of each retained rectangle under P. All moment estimates about the original centers hold up to absolute factors under this cut. We continue to use \(M,a\) from C, without assuming any crossed bound for recomputed means on \(C'\).

The probability ratio \(P_r(C'\times D)/P(C'\times D)\) is the sum over \(m\ge0\) of
\begin{equation}\label{e:level}
       T_m(r)=\frac{r^m}{m!}
          \left\langle\E_{C',U}\He_m(XU),\E_D\He_m(Y)\right\rangle .
\end{equation}
Expand the normalized scalar indicator in Hermites and condition on X and U using the generating function. Even at \(r=1\), scalar marginal mean-square convergence justifies integration against the other indicator. Odd terms vanish and \(T_0=1\). Null-zero rectangles have zero probability under each alternative by unchanged input marginals.

\begin{lemma}\label{l:levels}
For even \(2\le m\le B\),
\begin{equation}\label{e:low}
 |T_m(r)|\le C^m\max\left\{
       \left(\frac{r^4 BQ}{dm}\right)^{m/4},
       \left(\frac{r^2 B}{d}\right)^{m/2}\right\}
                  \quad\text{if }m\le Q\text{ or }m>d .
\end{equation}
For \(Q<m\le d\) with \(m\le B\),
\begin{equation}\label{e:mid}
 |T_m(r)|\le \left(C\max\{r\sqrt{B/d},r(B/d)^{1/4}\}\right)^m .
\end{equation}
Also
\begin{equation}\label{e:tail}
          \sum_{m>B}|T_m(r)|\le e^{3B}r^B\min(1,(B/d)^{B/4}).
\end{equation}
\end{lemma}

\begin{proof}
For the tail, the full matrix Hermite tensor is contracted on its column slots with \(\E U^{\otimes m}\). Its angular factor has squared norm
\(\E(U^\top U')^m\le\E|U^\top U'|^B\le(B/d)^{B/2}\)
for independent U and \(U'\), by spherical moments. For the two normalized indicators the squared coefficient norms divided by \(m!\) sum to the inverses of the respective Gaussian masses. Cauchy--Schwarz and \eqref{e:basic} prove \eqref{e:tail}.

For \(d<m\le B\), first fix U. Expand both Hermites about \(MU,\mu\). A slot with both means costs at most \(C\sqrt{dQ}\le C\sqrt{mB}\) by \eqref{e:cross}. A slot with one mean costs at most \(C\sqrt B\) times \(C\sqrt m\) on the other side by the fixed-direction estimate of Lemma~\ref{l:weight}, with budget B on both sides. Two centered slots paired together cost \((mB)^{1/2}\) by the two Hilbert norm estimates. These bounds are simultaneous for the respective sets of slots, with an overall factor \(C^m\). Indeed the distributions before subtracting means have the required density caps and the centered projections have the required moments. Divide by \(m!\) to get \((Cr^2B/m)^{m/2}\).

For \(Q<m\le\min(B,d)\), bound the scalar tensor by \(e^Q\sqrt{m!}\le C^m m^{m/2}\) using Bessel. Translate the full matrix tensor about M with i mean factors. The centered factor costs \(C^m(mB)^{(m-i)/4}\). The remaining angular contraction costs at most
\[
 \left\|\E_U(MU)^{\otimes i}\otimes U^{\otimes(m-i)}\right\|
       \le C^m(mB/d)^{i/2}(m/d)^{(m-i)/4}.
\]
Square and introduce an independent \(U'\). Use Cauchy--Schwarz on
\(\langle MU,MU'\rangle^i\langle U,U'\rangle^{m-i}\), with
\(\big\|\|MU\|\big\|_{2i}\lesssim\sqrt{iB/d}\) by summing squared projections in a singular basis, and \(\|U^\top U'\|_{2m}\lesssim\sqrt{m/d}\). This gives \eqref{e:mid} after division by \(m!\).

\paragraph{Low degrees.}
Let \(2\le m\le\min(Q,d)\). We give the coefficient extraction explicitly because a missing symmetrization here would lose the confidence dependence. Replace \(\He_m(XU)\) under its angular average by
\[
          (\|\xi\|/\sqrt d)^m\He_m(X\xi/\|\xi\|)
\]
for an independent d-dimensional standard Gaussian \(\xi\), dividing the expectation by \(\E(\|\xi\|/\sqrt d)^m\ge1\).
Of the m sample slots let l be along v and \(z=m-l\) perpendicular. On the Y side take t of the l slots to be means, leaving \(l-t\) fixed centered slots. The z perpendicular slots are centered. In the vector tensor the perpendicular slots are the row slots of \(\He_z(Z)\). Their column indices are contracted with a tensor obtained by taking the l-th derivative at zero of
\begin{equation}\label{e:gen}
 (1+y^2/d)^{-d/2}
 \exp\left(\frac{y^2\|\zeta\|^2}{2d(1+y^2/d)}\right)
 \E_\xi\left(\frac{\xi}{\sqrt{d(1+y^2/d)}}+
                   \frac{y\zeta}{d(1+y^2/d)}\right)^{\otimes z}.
\end{equation}
Indeed multiply \((\xi/\sqrt d)^{\otimes z}\) by
\(\exp(y\langle\zeta,\xi\rangle/\sqrt d-y^2\|\xi\|^2/(2d))\)
and complete the square in \(\xi\).

For j singleton columns and c pairs, \(z=j+2c,\ l=j+2a\) for an integer \(a\ge0\). There are \(z!/(2^c c!j!)\) placements. With \(x=y^2/\sqrt d\), the factor in \eqref{e:level} before pairing with Y, apart from \(r^m\) and the angular divisor, becomes
\begin{equation}\label{e:weight}
  \frac{d^{-m/4}}{2^c c!j!}\,w,\qquad
  w=[x^a](1+x/\sqrt d)^{-d/2-c-j}
       \exp\left(\frac{x(\sqrt d+\Delta)}{2(1+x/\sqrt d)}\right).
\end{equation}
The corresponding contractions are j copies of \(\zeta/\sqrt d\) and c copies of \(I_d/\sqrt d\). Here the choice of the l slots, derivative factor \(l!\) and the \(m!\) denominator leave \(1/z!\); the powers of d give \(d^{-(j+c+a)/2}\).

For \(|x|\le\sqrt m/4\), the terms proportional to \(\sqrt d\,x\) cancel in the logarithm, so its real part is at most \(Cm+C|\Delta||x|\). For \(a>0\) take Cauchy's estimate at radius \(a/(4(\sqrt m+|\Delta|))\) and apply \eqref{e:zeta} at order \(8a\). Since \(B\ge Q\), this gives
\begin{equation}\label{e:w}
                 \|w\|_{L^8(C')}\le
             \frac{C^m m^{a/2}}{a!}(B/Q)^{a/2}
\end{equation}
also for \(a=0\).

\paragraph{Separating singletons from pairs.}
Take fresh independent standard Gaussians G of the same shape as Z and g of perpendicular sample length. Put
\[
 Z_1=(Z+G)/\sqrt2,\quad Z_2=(Z-G)/\sqrt2,\quad
 u=\zeta/(D_0\sqrt d),\quad V=Z_1u+\sqrt{1-\|u\|^2}\,g ,
\]
clipping u to the unit ball outside the cut. Before restriction \((V,Z_2)\) is standard Gaussian independently of \(\zeta\). On the cut the random contractions of \(\He_z(Z)\) described after \eqref{e:weight} equal the conditional expectation given \(\zeta,Z\) of
\[
             2^{z/2} D_0^j\,\He_j(V)\otimes\He_{2c}(Z_2)
\]
with the remaining c pair contractions on the second factor and the prescribed slot order. Indeed for tests \(s,T\) on \(V,Z_2\), respectively, the conditional joint Hermite generating function is the one of Z at \((su^\top+T)/\sqrt2\). This follows by integrating G and g, including the negative cross term contributed by the two signs of G.

Define
\[
 \nu=\frac{\E_C[(Z-M_\perp)(\zeta-\E_C\zeta)]}{D_0\sqrt{2d}},\qquad
 W_0=(V-\nu-M_\perp u/\sqrt2,\ Z_2-M_\perp/\sqrt2).
\]
The shifts have combined length \(O(\sqrt B)\), since the off-diagonal block of the centered covariance defect in Lemma~\ref{l:clean} bounds \(\|\nu\|\).
Before the shifts the pair under \(C'\) is dominated by \(e^{3B}\) times its unrestricted Gaussian law, hence the coupling required by Lemma~\ref{l:weight} holds. The first component's projections involve the centered product
\((Z-M_\perp)(\zeta-\E_C\zeta)/\sqrt d\),
an off-diagonal block of the controlled quadratic. The term from \(\E_C\zeta\) is bounded using the linear estimate and \eqref{e:zeta}, and the fresh Gaussian projections have bounded conditional variances. The second component needs only the linear estimate. Consequently projections of \(W_0\) have \(L^p\) norm \(O(\sqrt p)\) up to order \(32m\), using \(m\le d\).

\paragraph{Averaging all pairings.}
Before expanding the shifts, replace the pair tensor \((I_d/\sqrt d)^{\otimes c}\) by its full symmetrization on the \(2c\) column indices,
\[
             J_c=\frac{\E_\omega\omega^{\otimes 2c}}
                           {(2c-1)!!\,d^{c/2}},
\]
with \(\omega\) standard Gaussian in dimension d. This replacement is exact: \(\He_{2c}(Z_2)\) is symmetric under simultaneous permutations of its sample and column indices, and the Y tensor is symmetric in the paired sample slots. Only after this replacement expand the joint Hermite about the displayed shifts, which may depend on \(\zeta\).

Let e slots be shifts, h of them from the \(2c\) paired slots. Thus \(e-h\le j\). A first-component shift is either \(\nu\) or a column of \(M_\perp/\sqrt2\) summed against a coordinate of u. For all the latter slots keep those coordinate indices free on the X side in a weight \(w\otimes u^{\otimes i}\), with i their number. Its fourth norm is at most \(\|w\|_4\). The joint tensor F of the remaining centered X slots, with those free indices, has norm at most
\[
                    C^m\|w\|_4 (mB)^{(z-e)/4}
\]
by Lemma~\ref{l:weight}. It is independent of the auxiliary \(\omega\).

For fixed \(\omega\), sum each of the h shifted paired column slots first on the Y side, giving the vector \(M_\perp\omega/\sqrt2\). Apply the fixed-slot estimate of Lemma~\ref{l:weight} to the centered Y tensor, in \(l-t+e\) specified slots. Sum squared norms over all free first-component column choices, since the squared column lengths sum to \(O(B)\). The resulting tensor \(G(\omega)\) has norm bounded by
\[
 C^m m^{(l-t+e)/2}(mQ)^{(z-e)/4}
                B^{(e-h)/2}\|M_\perp\omega\|^h.
\]
The remaining contraction, before the angular denominator, pairs F with
\(\E_\omega[\omega^{\otimes(2c-h)}\otimes G(\omega)]\),
up to permutation. Thus the dependence of the shifts on the sample projection has not been replaced by an independence assumption.

To bound this last expectation, square its norm with an independent copy \(\omega'\), then use Cauchy--Schwarz. Write \(s=2c-h\). The resulting norm is at most
\[
       \|\omega^\top\omega'\|_{2s}^{s/2}
                       (\E\|G(\omega)\|^2)^{1/2}.
\]
By conditioning on \(\omega\), \(\|\omega^\top\omega'\|_{2s}\lesssim\sqrt{cd}\) for \(s\le 2c\le d\). Also \(\big\|\|M_\perp\omega\|\big\|_{2h}\lesssim\sqrt{cB}\). Terms with zero exponent are omitted. Including the angular denominator, the cost replacing the last factor in the bound on \(G(\omega)\) is at most
\[
 C^m\frac{(cd)^{(2c-h)/4}(cB)^{h/2}}{c^c d^{c/2}}
            = C^m c^{-c/2} B^{h/2}(c/d)^{h/4},
\]
interpreted as one apart from \(C^m\) at \(c=0\).

\paragraph{Collecting powers.}
Multiplying \eqref{e:weight}, \eqref{e:w}, the t scalar means and the two tensor estimates, the contribution is at most
\[
 \frac{C^m r^m d^{-m/4}}{a!c!j!}
 Q^{t/2}m^{a/2}(B/Q)^{a/2}
 B^{e/2}(mB)^{(z-e)/4}m^{(l-t+e)/2}(mQ)^{(z-e)/4}
 c^{-c/2}(c/d)^{h/4}.
\]
With B replaced by Q and the last factor \((c/d)^{h/4}\) dropped, the powers after the factorials reduce to
\(c^{-c/2}Q^{(t+z)/2}m^{(a+m-t)/2}\).
Use \(Q^{-(l-t)/2}\le m^{-(l-t)/2}\), \(l=2a+j\), \(a+c+j=m/2\) and \(c^{-c/2}\le C^m m^{-c/2}\). The result is at most \(C^m Q^{m/2}m^{m/4}\). The ratio restoring B and the dropped factor is
\[
       (B/Q)^{(2a+z+e)/4}(c/d)^{h/4}
        \le (B/Q)^{m/4}(m B/(dQ))^{h/4}.
\]
Finally \(a!c!j!\ge(m/(6\exp(1)))^{m/2}\). This yields
\[
             C^m(r^4BQ/(dm))^{m/4}(mB/(dQ))^{h/4}.
\]
Taking the larger endpoint at \(h=0,m\), and absorbing at most exponentially many choices into the constant, proves \eqref{e:low}.
\end{proof}

\section{Confidence and the endpoint}\label{s:closing}

We now apply the same coefficient lemma with two choices of budgets. Fix the protocol coins. The union of the cut rectangles \(C'\times D\) has P probability at least \(0.97\cdot0.99>0.96\). The first factor already accounts for the exits and both crossed estimates. Each cut rectangle is contained in a single decision event. The additional rows in the proof have the same parameter and are ignored by the original protocol. For these fixed coins the probability of both an error and retention is at most the unrestricted error probability. Only the errors averaged over the coins are guaranteed to meet the prescribed cap.

\paragraph{Constant error at a fixed radius.}
Set \(k_X=k_Y=b+q+1\), so \(B=Q\). Take any \(0<\tau\le1\) and suppose \(\tau^2 B\le\epsilon\sqrt d\). At \(r=\tau\) the two terms in \eqref{e:low} are bounded by geometric sequences with bases tending to zero with \(\epsilon\), and \eqref{e:mid} is not needed. The tail \eqref{e:tail} is at most
\((e^3(\tau^4 B/d)^{1/4})^B\), also small. For sufficiently small \(\epsilon\) every retained rectangle has \(P_\tau\) mass at least \(0.9\) times its P mass. The sum of null and alternative errors is therefore at least \(0.9\cdot0.96>2/3\), by summing over the two decisions and averaging the seeds. This contradicts the required errors. Since \(b\ge1\), the result proves Theorem~\ref{t:edge}.

\paragraph{Small thresholds and variable confidence.}
Suppose \eqref{e:product} fails with right side \(\epsilon\) sufficiently small. Thus
\[
             b<\epsilon dL/\tau^2,\qquad
             \tau^4 q(b+q)/d<\epsilon L .
\]
By \eqref{e:scalar}, \(q\gtrsim L/\tau^2\). In particular q is positive. Take
\[
        k_Y=q+1,\qquad k_X=\max(b,q+1).
\]
The first strict inequality and the lower bound on q give \(k_X\le dk_Y\). Since \(b+q\lesssim\epsilon d/\tau^2\) by the second strict inequality,
\begin{equation}\label{e:assume}
         \tau^4 BQ/d\lesssim\epsilon L,\qquad
         \tau^2 B/d\lesssim\epsilon,\qquad L\lesssim Q.
\end{equation}
The constants are independent of \(\epsilon\), and \(C_0\) has already been fixed.

Choose a large absolute A and put
\[
                        M_*=\lceil A\tau^4 BQ/d\rceil.
\]
By \eqref{e:assume}, \(M_*\le Q\) for small enough \(\epsilon\).
For each fixed seed s (including all private coins), let \(f_s(x)\) be the probability under \(P_{\tau x}\) of retaining a rectangle deciding independence, for \(0\le x\le2\). Truncate the expansion \eqref{e:level} on each such rectangle after degree \(M_*\), weighting by its P probability and summing, to give a polynomial \(g_s\). For any fixed sufficiently large \(C_3\) we can choose A large and then \(\epsilon\) small enough to guarantee
\[
                    |g_s(x)-f_s(x)|\le e^{-C_3 M_*},\qquad g_s(0)=f_s(0).
\]
Indeed beyond \(M_*\) the first base in \eqref{e:low} is small by A. The second one and both in \eqref{e:mid} are small by \eqref{e:assume}. The tail past B is at most \((2e^3(\tau^4B/d)^{1/4})^B\). The P weights sum to at most one. This comparison also holds at \(2\tau=1\).

Write \(x_i=1+i/M_*\) for \(0\le i\le M_*\) and let \(\ell_i\) be the corresponding Lagrange basis polynomials. Write \(\alpha_s\) for the original null error and \(\beta_{s,i}\) for the original error under \(P_{\tau x_i}\) at seed s. Since \(f_s(x_i)\le\beta_{s,i}\), interpolation yields
\[
 0.96-\alpha_s\le g_s(0)
 \le\sum_{i=0}^{M_*}|\ell_i(0)|\bigl(\beta_{s,i}+e^{-C_3M_*}\bigr).
\]
Average the two outer expressions over s. They involve only the measurable errors of the original protocol, so no choice of retained polynomials measurable in s is required. After averaging over the original coins, the alternative cap holds for every direction and every radius \(\tau x_i\). The numerator products in \(\ell_i(0)\) are at most \(2^{M_*}\) in modulus, and the denominator products have modulus \(i!(M_*-i)!/M_*^{M_*}\). Thus
\[
         1/2<0.96-e^{-L}\le(4\exp(1))^{M_*}(e^{-L}+e^{-C_3M_*}).
\]
For comparison, the companion uses finite differences with a factor \(8^{M_*}\). To use its common grid bound one may first approximate the vector of average errors at the null and all grid points by a finite mixture of seeds, to arbitrary accuracy \(\eta>0\). Such an approximation exists by sampling finitely many seeds for this finite list of bounded functions. For the corresponding finite average of the polynomials, the value at zero exceeds \(1/2\) for small \(\eta\), and the grid values have modulus at most \(e^{-L}+\eta+e^{-C_3 M_*}\). Taking \(\eta\downarrow0\) gives the same order of bound.

Choosing \(C_3\) first in the interpolation estimate gives
\[
                   L\lesssim 1+A\tau^4 BQ/d\lesssim 1+C A\epsilon L .
\]
This is impossible for sufficiently large L. For the remaining bounded L, decrease \(\epsilon\) once more. The bounds \eqref{e:low}--\eqref{e:tail} at \(r=\tau\) now sum to less than \(0.1\) over all positive degrees by \eqref{e:assume}. The same overlap argument as for Theorem~\ref{t:edge} gives a contradiction. This proves \eqref{e:product}, completing Theorem~\ref{t:bill}.

The interpolation used several signal lengths in the alternative. Individual variable-confidence bounds, such as the coordinate comparison, already hold for a single prescribed length in their stated range. We have not proved the full variable-confidence resource region at a single length. Theorem~\ref{t:edge} concerns fixed error. As the threshold approaches one the available interval shrinks, and the allocation of bits at high confidence requires separate analysis.

\paragraph{Verification and assistance.}
The \href{https://github.com/joshnunley/gaussian-correlation-testing/tree/v1.0.0}{verification companion} gives Lean proofs of the arithmetic choice of protocol, a finite partition identity and its measurable dialogue counterpart, crossed moment identities and their realization on finite dialogues with positive leaf masses, a bound under slot-count constraints and a grid extrapolation inequality. Exact finite examples test coefficient formulas and a Gaussian splitting identity. The statistical theorems rely on written proofs, including the Gaussian estimates, construction and analysis of the protocols, transport, control of the stopping procedure and uniform polynomial approximation.

OpenAI Codex contributed extensively to the mathematical development, proof checking, writing and companion preparation under the author's direction. Separate AI readings contributed the direct directional comparison, the transport argument, clarifications of fixed slots and pre-jump covariances, the correction separating cutoff exits from retained leaves, and the seedwise interpolation argument. The complete-partition cancellation builds on an earlier unpublished argument of the same project.

\end{document}